\documentclass[11pt,a4paper]{article}

\usepackage{amsmath} 
\usepackage{amsthm} 
\usepackage{amssymb} 

\usepackage{microtype}

\usepackage{authblk}

\usepackage[pagebackref,colorlinks,linkcolor=NavyBlue,anchorcolor=blue,citecolor=NavyBlue]{hyperref}
\hypersetup{breaklinks=true}
\usepackage{xurl}

\usepackage[dvipsnames]{xcolor}
\usepackage[margin=1in,bottom=1in]{geometry}

\allowdisplaybreaks[3]

\usepackage{xspace}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\AtBeginDocument{%
  \DeclareFontShape{T1}{cmr}{m}{scit}{<->ssub*cmr/m/sc}{}%
}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}

\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{threeparttable}
\usepackage{makecell}

\usepackage{mathtools}
\usepackage{thmtools}
\makeatletter
\@ifundefined{newcounteralias}{}{%
  \@ifundefined{thmt@autorefsetup}{}{%
    \renewcommand\thmt@autorefsetup{%
      \@xa\def\csname\thmt@envname autorefname\@xa\endcsname\@xa{\thmt@thmname}%
    }%
  }%
}
\makeatother
\declaretheorem[style=plain,numberwithin=section]{theorem}
\declaretheorem[style=plain,numberlike=theorem]{lemma}
\declaretheorem[style=plain,numberlike=theorem]{definition}

\numberwithin{equation}{section}

\usepackage[capitalize,noabbrev]{cleveref}

\declaretheorem[style=plain,numberlike=theorem]{corollary}

\DeclarePairedDelimiter\rbra{\lparen}{\rparen}
\DeclarePairedDelimiter\sbra{\lbrack}{\rbrack}

\DeclarePairedDelimiter\abs{\lvert}{\rvert}
\DeclarePairedDelimiter\norm{\lVert}{\rVert}

\DeclarePairedDelimiter\ket{\lvert}{\rangle}
\DeclarePairedDelimiter\bra{\langle}{\rvert}
\newcommand{\ketbra}[2]{\ensuremath{\ket{#1}\bra{#2}}}

\DeclareMathOperator*{\E}{\mathbb{E}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\Real}{\operatorname{Re}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\binset}{\{0,1\}}
\newcommand{\Naturals}{\mathbb{N}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\PauliZ}{Z}
\newcommand{\CNOT}{\textnormal{\textsc{CNOT}}\xspace}

\newcommand{\QIPbit}{\textnormal{\textsf{QIP}\textsubscript{bit}\xspace}}
\newcommand{\SZK}{\textnormal{\textsf{SZK}}\xspace}
\newcommand{\QSZK}{\textnormal{\textsf{QSZK}}\xspace}
\newcommand{\IPbit}{\textnormal{\textsf{IP}\textsubscript{bit}\xspace}}
\newcommand{\PSPACE}{\textnormal{\textsf{PSPACE}}\xspace}

\renewcommand{\H}{\mathrm{H}}
\renewcommand{\S}{\mathrm{S}}
\newcommand{\td}{\mathrm{T}}

\newcommand{\SD}{\textnormal{\textsc{SD}}\xspace}
\newcommand{\QSD}{\textnormal{\textsc{QSD}}\xspace}
\newcommand{\QED}{\textnormal{\textsc{QED}}\xspace}
\newcommand{\QJS}{\ensuremath{\mathrm{QJS}}}

\newcommand{\ii}{\mathrm{i}}            
\newcommand{\vecop}{\operatorname{vec}} 
\newcommand{\braket}[2]{\ensuremath{\langle #1\vert #2\rangle}}

\makeatletter
\def\@buildmath#1{%
  \expandafter\def\csname bb#1\endcsname{\ensuremath{\mathbb{#1}}}%
  \expandafter\def\csname bf#1\endcsname{\ensuremath{\mathbf{#1}}}%
  \expandafter\def\csname sf#1\endcsname{\ensuremath{\mathsf{#1}}}%
  \expandafter\def\csname cal#1\endcsname{\ensuremath{\mathcal{#1}}}%
  \expandafter\def\csname rm#1\endcsname{\ensuremath{\mathrm{#1}}}%
  \expandafter\def\csname tt#1\endcsname{\ensuremath{\mathtt{#1}}}%
}
\def\@buildmathletters#1{%
  \ifx#1\relax\else
    \@buildmath{#1}%
    \expandafter\@buildmathletters
  \fi
} 
\@buildmathletters ABCDEFGHIJKLMNOPQRSTUVWXYZabcdefghijklmnopqrstuvwxyz\relax
\makeatother

\begin{document}
\setlength{\abovedisplayskip}{6pt}
\setlength{\belowdisplayskip}{6pt}

\title{Quantum polarization in the full natural regime}
\author{Yupan Liu\thanks{Email: \url{yupan.liu@epfl.ch}}}

\date{}
\maketitle

\begin{abstract}
The complexity class Quantum Statistical Zero-Knowledge ($\sf QSZK$) consists of promise problems that admit quantum interactive proof systems with the statistical zero-knowledge property, where closeness is measured by the trace distance. The \textsc{Quantum State Distinguishability Problem} (\textsc{QSD}), introduced by~\hyperlink{cite.Watrous02}{Watrous~(FOCS 2002)}, is thus widely regarded as the canonical $\sf QSZK$-complete problem. For more than two decades, the $\sf QSZK$ containment for $\textsc{QSD}[a,b]$ in the constant-parameter regime was known only for $a^2>b$. Very recently, this containment was strengthened to cover the \emph{natural regime} $a>b$ in~\hyperlink{cite.HL26}{Hu and Liu~(STACS 2027, to appear)}, and the same approach automatically extends to the shrinking gaps $a(n)-b(n)\geq 1/O(\log{n})$. 

In this work, we establish that the $\sf QSZK$ containment for $\textsc{QSD}[a,b]$ holds throughout the \emph{full natural regime}, where $a(n)-b(n)\geq 1/\!\poly(n)$. To this end, we give a Karp reduction to the \textsc{Quantum Entropy Difference Problem} (\textsc{QED}), introduced by~\hyperlink{cite.BASTS10}{Ben-Aroya, Schwartz, and Ta-Shma~(ToC, 2010)}. Our approach uses Coulson's integral formula to express the trace distance as a positive combination of log-determinants, and approximately implements each log-determinant as a \QED{} instance using a Schur complement.
\end{abstract}

\par\medskip
\begingroup
\setlength{\fboxsep}{9pt}%
\setlength{\fboxrule}{0.4pt}%
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\small
{\centering\textbf{Disclaimer}\par}
\smallskip
While preparing this manuscript, I became aware of a paper released by Anthropic~\cite{Claude26}. That paper work slightly extends the parameter regime for \(\SD[a,b]\in\SZK\) established in~\cite{HL26}, which appeared three months earlier and has just been accepted at STACS 2027. I observe that the techniques of~\cite{HL26} carry the improvement in~\cite{Claude26} over directly to \(\QSD[a,b]\in\QSZK\).

I had originally planned to release this manuscript in about a week. This development prompted me to release it early. At this stage, I understand the proof in broad outline. I used OpenAI's GPT-6.2 and GPT-6.3 Astra interactively to find and simplify the proof. Claude~Opus~5.5 generated the Introduction from my outline. Over several rounds of interaction with me, Claude~Opus~5.5 and GPT-6.3 Astra generated and revised all other technical sections.
\end{minipage}}%
\par
\endgroup

\section{Introduction}\label{sec:intro}

Quantum statistical zero-knowledge (\QSZK{}) was introduced in~\cite{Watrous02} as the quantum counterpart of statistical zero-knowledge (\SZK{}). Informally, a promise problem is in \QSZK{} if it admits a quantum interactive proof system in which an all-powerful prover convinces a polynomial-time quantum verifier on \emph{yes} instances, while the verifier learns essentially nothing beyond this fact: on \emph{yes} instances, its view of the interaction can be efficiently simulated up to a small error in the trace distance. The original definition requires this zero-knowledge property only against the \emph{honest} verifier, who follows the protocol, and this restriction was later shown not to change the power of the model: every problem with an honest-verifier quantum statistical zero-knowledge proof system also has one that is statistically zero-knowledge against arbitrary quantum verifiers~\cite{Watrous09}.

Inspired by the \SZK{}-complete \textsc{Statistical Difference Problem} (\SD{})~\cite{SV03}, the \textsc{Quantum State Distinguishability Problem} (\QSD{}) was introduced in~\cite{Watrous02} as the canonical \QSZK{}-complete problem. This complete problem has played a central role in characterizing \QSZK{}. In particular, it underlies the results in~\cite[Section~6]{Watrous02} that \QSZK{} is closed under complement, that $\QSZK\subseteq\PSPACE$, and that every honest-verifier \QSZK{} proof system can be parallelized to two messages, and complete problems of this kind also underlie the equivalence between honest-verifier and general \QSZK{}~\cite{Watrous09}.

Concretely, an instance of \QSD{} consists of the descriptions of two polynomial-size quantum circuits $Q_0$ and $Q_1$, each acting on $n$ qubits, and we take $n$ as the \emph{input length}. For $z\in\binset$, let $\rho_z$ be the state obtained by running $Q_z$ on $\ket{0}^{\otimes n}$ and tracing out all but $k$ specified output qubits. Given efficiently computable functions $a,b\colon\Naturals\to[0,1]$ with $b(n)<a(n)$, the promise problem $\QSD[a,b]$ asks whether the \emph{trace distance} $\td(\rho_0,\rho_1)\coloneqq\frac12\norm{\rho_0-\rho_1}_1$ is at least $a(n)$ (\emph{yes} instances) or at most $b(n)$ (\emph{no} instances); see \Cref{def:promises}. The trace distance is the quantum analog of the total variation distance in \SD{}: $(1+\td(\rho_0,\rho_1))/2$ is the optimal probability of telling $\rho_0$ and $\rho_1$ apart when one of them is given uniformly at random.

Although \QSD{} is \QSZK{}-hard~\cite[Theorem~14]{Watrous02}, the parameter regime of its \QSZK{} containment was confined to the \emph{polarizing regime} $a^2>b$ for a long time. The containment in~\cite[Theorem~10]{Watrous02} adapts the polarization lemma for \SD{}~\cite{SV03} to the trace distance, which requires $a^2>b$, and subsequent improvements of the precision~\cite{Liu25,HL26} remained in this regime. Only very recently, the containment was extended to the \emph{natural regime} $a>b$ with logarithmic precision~\cite{HL26}. Three months later, a new \SZK{} containment for \SD{} appeared in~\cite{Claude26}, which we observe can be combined with the machinery of~\cite{HL26} to slightly extend the parameter regime for \QSD{}.\footnote{To extend~\cite[Corollary~5.3]{Claude26} from \SD{} to \QSD{}, let $X\in[0,1]$ be a random variable with tail $\Pr[X>t]=G(t;\rho_0,\rho_1)$ for $t\ge0$, where $G$ is defined in the proof of~\cite[Lemma~4.6]{HL26}. Equations~(4.1)--(4.4) therein give $\E X=\td(\rho_0,\rho_1)$ and $\E\varphi(\lambda X)=\QJS(\rho_++\lambda\rho_-,\rho_+-\lambda\rho_-)/\ln2$ for $0\le\lambda\le1/2$, where $\rho_\pm=(\rho_0\pm\rho_1)/2$ and $\varphi(x)=1-\H_2((1+x)/2)$. Thus, $X$ replaces the absolute bias in~\cite[Section~6]{Claude26}. The convex polynomial $f$ in~\cite[Lemma~6.1]{Claude26} satisfies $f(\E X)\le\E f(X)\le\E X$ and $f(a)\ge b+(a-b)^2/2$. The signed approximation in~\cite[Lemma~6.2]{Claude26} then gives a reduction to \QED{} using $2^{O(R)}\poly(1/(a-b))$ copies. Rounding $a$ down and $b$ up to dyadic rationals within $(a-b)^2/16$ preserves both parameter bounds.} In this work, we establish the \QSZK{} containment of \QSD{} throughout the \emph{full natural regime}:

\begin{theorem}[Quantum polarization in the natural regime, informal version of \Cref{thm:main}]
\label{thm:main-informal}
Let $a(n)$ and $b(n)$ be efficiently computable functions such that $0 \leq b(n) < a(n) \leq 1$. Then 
\[ \QSD[a,b]\in\QSZK \quad\text{whenever } a(n)-b(n)\ge1/\!\poly(n). \]
\end{theorem}

\Cref{table:regimes} summarizes the parameter regimes in which $\QSD[a,b]\in\QSZK$ is known.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.2}
\begin{threeparttable}
\begin{tabular}{@{}llc@{}}
\toprule
Reference & Parameter regime & Main tool\\
\midrule
\cite[Theorem~10]{Watrous02} & $a(n)^2-b(n)\geq 1/O(\log{n})$ & Polarization lemma\\
\midrule
\cite[Theorem~4.5]{Liu25} & $a(n)^2-\sqrt{2\ln2}\,b(n)\ge1/\poly(n)$ & \QJS{}\tnote{a}\\
\midrule
\cite[Theorem~B.1]{HL26} & $a(n)^2-b(n)\ge1/\poly(n)$ & Parameterized \QJS{}\\
\midrule
\cite[Theorem~4.4]{HL26} & $a(n)-b(n)\ge1/O(\log n)$ & Signed combination of \QJS{}\\
\midrule
\makecell[l]{\cite[Corollary~5.3]{Claude26}\\\cite[Lemma~4.6]{HL26}} & \makecell[l]{$a(n)-b(n)\ge1/\poly(n)$ and\\[2pt]$\frac{b(n)(1-a(n))}{a(n)(a(n)-b(n))}=O(\log n)$} & \makecell{Jackson kernel and\\ signed combinations of QJS}\\
\midrule
\Cref{thm:main-informal} & $a(n)-b(n)\ge1/\poly(n)$ & \makecell{Positive combination of\\log-determinants as \QED{} instances}\\
\bottomrule
\end{tabular}
\begin{tablenotes}[flushleft]
\footnotesize
\item[a] $\QJS(\rho_0,\rho_1)\coloneqq\S((\rho_0+\rho_1)/2)-(\S(\rho_0)+\S(\rho_1))/2$, where $\S(\rho)\coloneqq-\Tr(\rho\ln\rho)$.
\end{tablenotes}
\caption{Parameter regimes in which $\QSD[a,b]\in\QSZK$ is known.}
\label{table:regimes}
\end{threeparttable}
\end{table}

Beyond the containment itself, \QSD{} also connects \QSZK{} to interactive proof systems with a laconic prover, introduced in~\cite{GVW02}. Analogous to the classical correspondence between $\IPbit$ and \SZK{}, \QSD{} is complete for $\QIPbit$~\cite{HL26}, the class of promise problems that admit two-message quantum interactive proof systems in which the prover replies with a single classical bit; this yields $\QIPbit[c,s]\subseteq\QSZK$ whenever $c(n)-s(n)\ge1/O(\log n)$~\cite[Theorem~4.1]{HL26}. Combining \Cref{thm:main-informal} with the \QIPbit{}-hardness of $\QSD$~\cite[Theorem~3.7]{HL26} extends this containment to inverse-polynomial gaps; we omit the straightforward proof.

\begin{corollary}[\QIPbit{} is in \QSZK{} in the full natural regime]
\label{cor:QIPbit}
Let $c,s\colon\Naturals\to[0,1]$ be efficiently computable functions with $s(n)<c(n)$ for every $n$. If $c(n)-s(n)\ge1/\poly(n)$ for all sufficiently large $n$, then $\QIPbit[c,s]\subseteq\QSZK$.
\end{corollary}

Since $\QSZK\subseteq\QIPbit$~\cite[Section~5]{BSW11}, \Cref{cor:QIPbit} shows that $\QIPbit=\QSZK$, where \QIPbit{} denotes the union of $\QIPbit[c,s]$ over all $c(n)-s(n)\ge1/\poly(n)$.

\subsection{Proof overview}\label{sec:overview}

We prove \Cref{thm:main-informal} by a deterministic polynomial-time Karp reduction from \QSD{} to \QED{}, which is in \QSZK{}~\cite{BASTS10}. Let $\rho_\pm\coloneqq(\rho_0\pm\rho_1)/2$, so that $\td(\rho_0,\rho_1)=\norm{\rho_-}_1$, and for a square matrix $A$ let
\[
 F(A)\coloneqq\ln\det(I+A^\dagger A)=\sum_i\ln\rbra*{1+s_i(A)^2},
\]
where $s_i(A)$ are the singular values of $A$. For a pair of circuits, our construction follows the chain
\begin{subequations}\label{eq:overview}
\begin{align}
 \pi\norm{\rho_-}_1
 &\overset{\text{(1)}}{=}\int_0^\infty F\rbra*{\frac{\rho_-}{u}}\dd u
 \overset{\text{(2)}}{\approx}\sum_{j=0}^{J-1}\sum_{t=\lambda}^{2\lambda-1}\frac1N\,F\rbra*{\frac{N\rho_-}{t}}
 \overset{\text{(3)}}{\approx}\sum_{j,t}\frac1d\,F\rbra*{\frac{Y\PauliZ Y^\dagger}{t}}\\
 &\overset{\text{(4)}}{\approx}\sum_{j,t}\sbra*{\frac{\S(MM^\dagger)-\S(MM^\dagger+I)}{d}-2-2\ln(\lambda t)}
 \overset{\text{(5)}}{=}16\lambda^2\,\delta .
\end{align}
\end{subequations}
Here $N=2^{j+1}$, the dimension $d$ depends on $j$, the matrices $Y$ and $M$ are built from the pair, with $Y$ depending on $j$ and $M$ on $j$ and $t$, and $\delta$ is the contribution of the pair to the entropy difference of the two states constructed in Step~(5).

The chain consists of three stages. Steps~(1) and~(2) express the trace norm as a \emph{positive} combination of the log-determinants $F(N\rho_-/t)$ over polynomially many cutoffs $t/N$. Step~(3) realizes each operator $N\rho_-/t$, up to a small error in $F$, as $Y\PauliZ Y^\dagger/t$ for a matrix $Y$ whose vectorization can be prepared from the input circuits. Steps~(4) and~(5) turn each log-determinant into the entropy change of an efficiently preparable matrix and collect all these changes into the entropy difference of two states. We apply the chain to the input pair and to a reference pair of states at trace distance $\tau$, a dyadic number close to $(a+b)/2$, with opposite signs. The resulting entropy difference is approximately $\pi(\norm{\rho_-}_1-\tau)/(16\lambda^2)$, whose sign decides the instance. We now explain the steps in turn.

\paragraph{Steps~(1) and~(2): An integral representation and its discretization.}
For real $y$, integration by parts gives $\int_0^\infty\ln(1+y^2/u^2)\,\dd u=\pi\abs y$. Summing over the eigenvalues of $\rho_-$ gives~(1), a form of Coulson's integral formula (\Cref{lemma:kernel}). We call $u$ the \emph{cutoff}: an eigenvalue $y$ of $\rho_-$ contributes about $y^2/u^2$ to $F(\rho_-/u)$ if $\abs y\ll u$ and about $2\ln(\abs y/u)$ if $\abs y\gg u$, so $F(\rho_-/u)$ mainly sees the eigenvalues of size at least $u$. Hence~(1) writes the trace norm as a positive combination of these log-determinants over all cutoffs, and no cancellation between different cutoffs is needed.

To discretize the integral, we write $u=t/N$, where $N=2^{j+1}$ is a power of two with $0\le j<J$ and $t$ is an integer with $\lambda\le t<2\lambda$. For fixed $N$, the $\lambda$ values of $t$ cut the range $\lambda/N\le u<2\lambda/N$ into pieces of length $1/N$, which gives the weight $1/N$ in~(2), and these ranges tile $[\lambda/2^J,\lambda)$ as $j$ varies. Two kinds of errors arise. The error of the Riemann sum is at most $1/\lambda$ for each $j$, since $u\mapsto F(\rho_-/u)$ is monotone and $F(\rho_-/u)\le\norm{\rho_-}_1/u$. The tail over $[\lambda,\infty)$ is small since $F(\rho_-/u)\le\norm{\rho_-}_2^2/u^2$, and the tail over $(0,\lambda/2^J)$ is small since $\rho_-$ has at most $2^k$ nonzero eigenvalues. Together, these errors are $O(J/\lambda)$ once $J$ grows like $k+\log(1/\varepsilon)$, and thus at most $\varepsilon$ once $\lambda$ grows like $J/\varepsilon$ (\Cref{lemma:average}). It thus suffices to produce each of the $J\lambda$ terms $\frac1NF(N\rho_-/t)$ up to an error $O(1/\lambda^2)$.

\paragraph{Step~(3): A single cutoff from purifications.}
The input circuits prepare $\vecop(X)$ for an amplitude matrix $X=[\,X_0\ \ X_1\,]$ with $\rho_-=X\PauliZ X^\dagger$, where $\PauliZ$ is the sign of a control qubit (\Cref{sec:amplitude}). Since circuits prepare unit vectors, neither the amplification $N$ in $N\rho_-$ nor the weight $1/N$ can be put into amplitudes, and we obtain both from dimensions instead. If $Y=\sqrt N\,(X\otimes I_{d/N})$, then $\vecop(Y)/\sqrt d$ is a unit vector and $Y\PauliZ Y^\dagger=N\rho_-\otimes I_{d/N}$, so~(3) holds with equality. However, this $Y$ has $d/N$ times as many columns as $X$, so it fits into the $d\times d$ blocks used in Step~(4) only if $N$ is at least the number of columns of $X$.

For smaller $N$, we realize $Y$ only approximately, by applying an isometry, the \emph{subset-controlled addition} (\Cref{def:iso}), to both the output register and the discarded register of the purifications: it moves part of the output register into the columns and part of the discarded register into the rows. With $B\coloneqq Y\PauliZ Y^\dagger/t$, we show that the error of~(3) at each cutoff is at most $8/t^2$ (\Cref{lemma:one-scale}). The proof compares the traces of the convex functions $y^2\pm\ln(1+y^2)$ along a chain of matrices from $N\rho_-/t\otimes I$ to $B$: since both traces increase along each link, the change of $F$ along the link is at most the change of the squared Hilbert--Schmidt norm, and the latter can be computed exactly from the purities of the outputs of the isometry (\Cref{lemma:purity}).

\paragraph{Steps~(4) and~(5): From log-determinants to \QED{} instances.}
The product $Y\PauliZ Y^\dagger$ cannot be prepared directly, but a Schur complement produces it. For
\[
 M\coloneqq\begin{pmatrix}\lambda I&\sqrt\lambda\,Y\\ \ii\sqrt\lambda\,\PauliZ Y^\dagger&tI\end{pmatrix},
\]
the Schur complement with respect to the block $tI$ is $\lambda(I-\ii B)$. As $B$ is Hermitian, $\abs{\det(I-\ii B)}^2=\det(I+B^2)$, so $\ln\det(MM^\dagger)=2d\ln(\lambda t)+F(B)$ exactly. A log-determinant is in turn an entropy change: merging maximally mixed noise into $MM^\dagger$ gives
\[
 \S(MM^\dagger)-\S(MM^\dagger+I)=2d+\ln\det(MM^\dagger)+E,\qquad 0\le E\le\frac{15d}{\lambda^2},
\]
where $\S(\omega)\coloneqq-\Tr(\omega\ln\omega)$ also for unnormalized $\omega\succeq0$. The upper bound on $E$ requires that $M$ have few small singular values, which uses the phase $\ii$ once more: the Hermitian part of $\mathrm{diag}(I,\ii\PauliZ)\,M$ is $\lambda I\oplus0$ (\Cref{lemma:schur}). So each term of~(2) is, up to $O(1/\lambda^2)$ and a known constant, the entropy change of a single matrix.

It remains to turn these entropy changes into instances of \QED{}. Informally, the promise problem $\QED[g]$, introduced in~\cite{BASTS10}, asks, given two state-preparation circuits as in \QSD{}, whether $\S_2(\rho_0)-\S_2(\rho_1)\ge g(n)$ or $\S_2(\rho_0)-\S_2(\rho_1)\le-g(n)$, where $\S_2(\rho)\coloneqq\S(\rho)/\ln2$ is the von Neumann entropy in bits; $\QED[g]$ is in \QSZK{} whenever $g(n)\ge1/\poly(n)$ (\Cref{lemma:qed}). Step~(5) implements each log-determinant as a \QED{} instance, exactly and by standard techniques (\Cref{lemma:circuits}). For each pair and each cutoff index $(j,t)$, a small circuit prepares $\vecop(M)$ and the noise $\vecop(I)$ by an equal-weight linear combination of unitaries, and marks the noise by a bit. Keeping or discarding this bit yields a block proportional to $MM^\dagger\oplus I$ or $MM^\dagger+I$, respectively, so these two circuits form a \QED{} instance whose entropy difference is $1/(16\lambda^2)$ times the corresponding term of~(4), up to the known constant $2+2\ln(\lambda t)$. As entropy is additive under tensor products, such instances combine easily: tensor products add their entropy differences, and exchanging the two circuits negates it. The final instance is the tensor product of the instances for the input pair and of the exchanged instances for the reference pair. The known constants cancel, so its entropy difference is exactly $1/(16\lambda^2)$ times the difference between the right-hand sides of~(4) for the two pairs. Taking tensor powers finally amplifies this difference to $1/2$.

\section{Preliminaries}
\label{sec:prelim}

We follow the notation of~\cite{HL26}: $\log$ and $\ln$ denote the base-$2$ and natural logarithms, $\S(\rho)\coloneqq-\Tr(\rho\ln\rho)$ and $\S_2(\rho)\coloneqq\S(\rho)/\ln2$, with $0\ln0\coloneqq0$; we use the same formula for $\S(\omega)$ when $\omega\succeq0$ is not normalized, so that $\S(a\omega)=a\S(\omega)-a\Tr(\omega)\ln a$ for $a>0$. We write $\norm{A}_p$ for the Schatten $p$-norm, $s_1(A)\ge s_2(A)\ge\cdots$ for the singular values of a square matrix $A$, and $\abs A\coloneqq(A^\dagger A)^{1/2}$. For a matrix $V$ whose rows and columns are indexed by computational basis states of two registers, $\vecop(V)\coloneqq\sum_{x,y}V_{x,y}\ket{x}\ket{y}$; tracing out the second register of $\vecop(V)\vecop(V)^\dagger$ gives $VV^\dagger$. Matrices of different sizes are compared by padding with zeros; every function we apply to matrices vanishes at $0$, so its trace does not depend on the padding.

\subsection{Promise problems and circuits}

The input circuits are explicit polynomial-size unitary circuits over the gate set $\{H,T,\CNOT\}$, followed by discarding registers. The controlled versions of $H$, $T$, and \CNOT, and the Toffoli gate, have entries in $\mathbb Z[1/\sqrt2,\ii]$, so each has an exact constant-size implementation over the same gate set with at most one clean ancilla~\cite{GS13}. The entrywise complex conjugate $\overline{Q}$ of a circuit $Q$ is obtained by replacing each $T$ by $T^7$. An efficiently computable threshold admits a dyadic approximation within $2^{-r}$ in time $\poly(n,r)$. Thresholds are evaluated at the original input length $n$, before any padding.

\begin{definition}[Distance and entropy promises, adapted from {\cite[Definition~2.4 and Section~4.1.2]{HL26}}]\label{def:promises}
Let $Q_0$ and $Q_1$ be polynomial-size circuits on $m$ qubits with $k$ specified output qubits, let the input length be $n\coloneqq m$, and let $\rho_z$ be the state of the output qubits after applying $Q_z$ to $\ket{0}^{\otimes m}$. For $0\le b(n)<a(n)\le1$ and $g(n)>0$, the promises are
\[
\begin{array}{c|cc}
 &\text{yes}&\text{no}\\ \hline
 \QSD[a,b]&\td(\rho_0,\rho_1)\ge a(n)&\td(\rho_0,\rho_1)\le b(n)\\
 \QED[g]&\S_2(\rho_0)-\S_2(\rho_1)\ge g(n)&\S_2(\rho_0)-\S_2(\rho_1)\le -g(n).
\end{array}
\]
\end{definition}

The problem $\QED[1/2]$ is in $\QSZK$~\cite[Section~5]{BASTS10}, and tensor powers extend this containment to inverse-polynomial gaps. The following statement appears as~\cite[Theorem~2.20]{Liu25} and~\cite[Lemma~4.9]{HL26}.

\begin{lemma}[\QED{} is in \QSZK{}, adapted from {\cite[Section~5]{BASTS10}}]\label{lemma:qed}
For every efficiently computable $g\colon\Naturals\to\mathbb R_{>0}$ with $g(n)\ge1/\poly(n)$, the problem $\QED[g]$ is in $\QSZK$. In particular, $\QED[1/2]\in\QSZK$.
\end{lemma}

\subsection{Two matrix facts}\label{sec:facts}

\begin{lemma}[Schur's determinant formula {\cite[Equations~(0.8.5.1)--(0.8.5.2)]{HJ13}}]\label{lemma:det}
Let $M=\bigl(\begin{smallmatrix}M_{11}&M_{12}\\ M_{21}&M_{22}\end{smallmatrix}\bigr)$ be a complex block matrix with square diagonal blocks and invertible $M_{22}$. Its Schur complement $M/M_{22}\coloneqq M_{11}-M_{12}M_{22}^{-1}M_{21}$ satisfies $\det M=\det M_{22}\cdot\det(M/M_{22})$.
\end{lemma}

\begin{lemma}[Klein's inequality {\cite[Theorem~2.11]{Car10}}]\label{lemma:klein}
Let $A,C$ be Hermitian matrices of the same size, and let $h\colon\mathbb R\to\mathbb R$ be differentiable and convex. Then
\[
 \Tr h(C)-\Tr h(A)\ge\Tr\rbra*{(C-A)\,h'(A)} .
\]
For positive definite $A$ and $C$, it suffices that $h$ be differentiable and convex on $(0,\infty)$.
\end{lemma}

\subsection{Amplitude matrices}\label{sec:amplitude}

Let $Q_0,Q_1$ be as in \Cref{def:promises}. Split their qubits into the output register $\sfA$ ($k$ qubits) and the discarded register $\sfR$, and let $\ket{\psi_z}\coloneqq Q_z\ket{0^m}$. The \emph{amplitude matrices} $X_0,X_1$, with rows indexed by $\sfA$ and columns by $\sfR$, are
\[
 X_z\coloneqq\tfrac1{\sqrt2}\,\vecop^{-1}\rbra*{\ket{\psi_z}}.
\]
Then $X_zX_z^\dagger=\rho_z/2$, so $\rho_\pm=X_0X_0^\dagger\pm X_1X_1^\dagger$; in particular $\rank\rho_-\le2^k$ and $\norm{\rho_-}_2\le\norm{\rho_-}_1=\td(\rho_0,\rho_1)\le1$. Applying $H$ to a control qubit $\sfC$ and then $Q_z$ controlled on $\sfC=z$ prepares $\vecop(X)$ for $X\coloneqq[\,X_0\ \ X_1\,]$, whose columns are indexed by $\sfC\sfR$; thus $\norm X_2=1$ and $\rho_-=X\PauliZ X^\dagger$, where $\PauliZ$ is the Pauli $Z$ on $\sfC$. Using $\overline{Q_z}$ instead prepares $\vecop(\overline X)$. Appending qubits in the state $\ket0$ to $\sfA$ or $\sfR$ pads $X_z$ with zero rows or columns and $\rho_-$ with zeros.

\section{One cutoff}\label{sec:one-scale}

This section proves the approximations~(3) and~(4) in \Cref{eq:overview} at a single cutoff. \Cref{sec:kernel} collects the properties of the kernel used throughout, \Cref{sec:scale} proves~(3) (\Cref{lemma:one-scale}), and \Cref{sec:schur} proves~(4) (\Cref{lemma:schur}).

\subsection{The kernel}\label{sec:kernel}

\begin{lemma}[The kernel]\label{lemma:kernel}
Let $f(y)\coloneqq\ln(1+y^2)$ and $f_\pm(y)\coloneqq y^2\pm f(y)$ for real $y$, and $F(A)\coloneqq\sum_if(s_i(A))=\ln\det(I+A^\dagger A)$ for a square matrix $A$, so that $F(A)=\Tr f(A)$ for Hermitian $A$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=*]
 \item\label{item:integral} $\int_0^\infty F(A/u)\,\dd u=\pi\norm A_1$ for every square matrix $A$;
 \item\label{item:bounds} $f$ is even and nondecreasing on $[0,\infty)$, $0\le f(y)\le\min\{y^2,\abs y,2\sqrt{\abs y}\}$, and $f_+$ and $f_-$ are even, convex, and nondecreasing on $[0,\infty)$.
\end{enumerate}
\end{lemma}

\begin{proof}
\ref{item:integral} For $y\ne0$, integration by parts gives
\[
 \int_0^\infty\ln\rbra*{1+\frac{y^2}{u^2}}\dd u=\sbra*{u\ln\rbra*{1+\frac{y^2}{u^2}}}_0^\infty+\int_0^\infty\frac{2y^2}{u^2+y^2}\,\dd u=\pi\abs y,
\]
as the boundary term vanishes at both ends; sum over the singular values of $A$. This is a form of Coulson's integral formula.\footnote{Related trace-norm formulas appear in~\cite[Theorem~3]{Gho22}; the Hermitian case is used to estimate trace distance in~\cite[Section~3.1]{Pat26}.}

\ref{item:bounds} Since $\abs{f''(y)}=2\abs{1-y^2}/(1+y^2)^2\le2$, the even functions $f_\pm$ are convex, hence nondecreasing on $[0,\infty)$. For $y\ge0$ we have $0\le f'(y)=2y/(1+y^2)\le\min\{2y,1\}$, which gives $f(y)\le\min\{y^2,\abs y\}$. Finally, $f(y)\le2\ln(1+\abs y)\le2\sqrt{\abs y}$, by $1+x\ge2\sqrt x$ and integration from $0$ to $\abs y$.
\end{proof}

\subsection{Setting the cutoff}\label{sec:scale}

Step~(3) needs a matrix $Y$ with $\frac1dF(Y\PauliZ Y^\dagger/t)\approx\frac1NF(N\rho_-/t)$ and $\norm Y_2^2=d$. We obtain it by applying the following isometry to both registers of the purifications.

\begin{definition}[Subset-controlled addition]\label{def:iso}
Let $q\ge1$, $w\coloneqq2^q$, $\ell\ge0$, and $L\coloneqq2^\ell w^\ell$. For $S\subseteq\{1,\ldots,\ell\}$, let $U_S$ be the permutation of $(\binset^q)^{1+\ell}$ mapping $(x,a_1,\ldots,a_\ell)$ to $(y,b_1,\ldots,b_\ell)$, where $\oplus$ is bitwise addition and
\[
 y\coloneqq x\oplus\bigoplus_{i\in S}a_i,\qquad b_i\coloneqq a_i\oplus[\,i\in S\,]\,y .
\]
The isometry $V$ from a $q$-qubit register $\sfI$ to registers $\sfI_1$ and $\sfI_2$, of dimensions $w^{\ell+1}$ and $L$, is
\[
 V\ket{x}_{\sfI}\coloneqq\frac1{\sqrt L}\sum_{S}\ \sum_{a_1,\ldots,a_\ell}U_S\ket{x,a_1,\ldots,a_\ell}_{\sfI_1}\otimes\ket{a_1,\ldots,a_\ell,S}_{\sfI_2}.
\]
Let $\Phi\coloneqq\Tr_{\sfI_2}(V\cdot V^\dagger)$ and $\Psi\coloneqq\Tr_{\sfI_1}(V\cdot V^\dagger)$; they act as the identity on other registers.
\end{definition}

To implement $V$, prepare $\ell$ maximally entangled pairs of dimension $w$ between $\sfI_1$ and $\sfI_2$ and $\ell$ subset qubits in the state $\ket+$; then, controlled on the subset qubits, add the selected $a_i$ into $x$, and add the result $y$ into the selected $a_i$. This takes $O(\ell q)$ Hadamard, \CNOT, and Toffoli gates.

\begin{lemma}[Purities]\label{lemma:purity}
Let $\gamma\coloneqq(2^\ell-1)/w$. For every Hermitian $\Theta$ on $\sfI\otimes\sfE$, with $\Theta'\coloneqq\Tr_{\sfI}\Theta$,
\begin{equation}\label{eq:purities}
 L\norm{\Phi(\Theta)}_2^2=\norm\Theta_2^2+\gamma\norm{\Theta'}_2^2,\qquad
 L\norm{\Psi(\Theta)}_2^2=\norm{\Theta'}_2^2+\gamma\norm\Theta_2^2 .
\end{equation}
\end{lemma}

\begin{proof}
The first identity is a direct computation in the Pauli basis. Conjugation by $U_S$ maps a non-identity Pauli operator on $\sfI$ to an operator that acts as that Pauli operator on the registers $b_i$ with $i\in S$ and as the identity on the other registers $b_i$. Hence different subsets $S$ produce orthogonal operators, and only the identity component of $\Theta$ contributes to the cross terms. The second identity follows from the first by passing to a purification, as $\Phi$ and $\Psi$ are complementary channels.

\emph{The first identity.} We have $L\Phi(\Theta)=\sum_SU_S(\Theta\otimes I_{w^\ell})U_S^\dagger$. Up to a phase, a $q$-qubit Pauli operator has the form $P\ket x=(-1)^{v\cdot x}\ket{x\oplus u}$. Replacing $x$ by $x\oplus u$ replaces $y$ by $y\oplus u$ and each $b_i$ with $i\in S$ by $b_i\oplus u$; and since $x=y\oplus\bigoplus_{i\in S}(b_i\oplus y)$, the phase $(-1)^{v\cdot x}$ is a phase depending on $y$ times $\prod_{i\in S}(-1)^{v\cdot b_i}$. Hence $U_S(P\otimes I)U_S^\dagger$ acts as $P$ on $b_i$ for $i\in S$ and as $I$ on $b_i$ for $i\notin S$. So if $S\ne S'$ and $P\ne I$, the operators $U_S(P\otimes I)U_S^\dagger$ and $U_{S'}(P'\otimes I)U_{S'}^\dagger$ are orthogonal for every $P'$, as they differ between $P$ or $P'$ and $I$ at a position in the symmetric difference. Expanding $\Theta=\sum_PP\otimes\Theta_P$, with $\Theta_I=\Theta'/w$, the terms $S\ne S'$ of $\norm{L\Phi(\Theta)}_2^2$ each contribute $\norm{I_w\otimes(\Theta'/w)\otimes I_{w^\ell}}_2^2=w^{\ell-1}\norm{\Theta'}_2^2$, and the terms $S=S'$ each contribute $w^\ell\norm\Theta_2^2$. There are $2^\ell(2^\ell-1)$ and $2^\ell$ of them; divide by $L$.

\emph{The second identity.} Let $\Theta\succeq0$ and let $\ket\theta$ on $\sfI\sfE\sfE'$ purify it. In $(V\otimes I)\ket\theta$, the marginal $\Psi(\Theta)$ on $\sfI_2\sfE$ has the same nonzero spectrum as the marginal $\Phi(\tilde\Theta)$ on $\sfI_1\sfE'$, where $\tilde\Theta\coloneqq\Tr_{\sfE}\ketbra\theta\theta$; likewise $\tilde\Theta$ and $\Theta'$, and $\Tr_{\sfI}\tilde\Theta$ and $\Theta$. Apply the first identity to $\tilde\Theta$. Both sides are quadratic forms in $\Theta$ that agree on positive definite matrices, hence everywhere.
\end{proof}

\begin{lemma}[One cutoff]\label{lemma:one-scale}
Let $q\ge1$, $w\coloneqq2^q$, and let $N$ be a power of two with $2\le N\le2w$. Let $V$, $L$, and $\gamma$ be as in \Cref{def:iso,lemma:purity} with $\ell\coloneqq\log(2w/N)$, and let $d\coloneqq NL^2$. Let $X_0,X_1$ be the amplitude matrices of a pair whose registers $\sfA$ and $\sfR$ both have $q$ qubits. Apply $V$ to $\sfA$ and to $\sfR$, with outputs $\sfA_1,\sfA_2$ and $\sfR_1,\sfR_2$, and define $Y$ by
\[
 \vecop(Y)/\sqrt d\coloneqq(V_{\sfA}\otimes V_{\sfR}\otimes I_{\sfC})\vecop(X),
\]
with rows indexed by $\sfA_1\sfR_2$ and columns by $\sfC\sfA_2\sfR_1$. Then $Y$ is a $(d/2)\times d$ matrix with $\norm Y_2^2=d$, and for every $t>0$, the matrix $B\coloneqq Y\PauliZ Y^\dagger/t$ satisfies
\[
 \abs*{\frac1dF(B)-\frac1NF\rbra*{\frac{N\rho_-}t}}\le\frac8{t^2}.
\]
\end{lemma}

\begin{proof}
We compare $F(B)$ with $L^2F(H)$, where $H\coloneqq N\rho_-/t$, along the chain of Hermitian matrices $H\otimes I_{L^2}$, $H_1$, $H_2$, $B$ defined below. Along each link, the traces of both convex functions $f_+$ and $f_-$ increase; this bounds the change of $F$ along the link by the change of the squared Hilbert--Schmidt norm, which \Cref{lemma:purity} computes exactly. We first check the dimensions and express $B$ through the channels $\Phi$ and $\Psi$, then compare traces, and finally bound the squared norms.

\emph{Dimensions and the matrix $B$.} Since $2^\ell w=2w^2/N$, the registers $\sfA_1,\sfR_1$ have dimension $w^{\ell+1}=NL/2$ and $\sfA_2,\sfR_2$ have dimension $L$, which gives the shape of $Y$; and $\norm Y_2^2=d\norm X_2^2=d$. Also $\gamma\le2^\ell/w=2/N\le1$.

Let $\Theta\coloneqq\frac N{2t}(\ketbra{\psi_0}{\psi_0}-\ketbra{\psi_1}{\psi_1})$ on $\sfA\sfR$, $H\coloneqq\Tr_{\sfR}\Theta=N\rho_-/t$, and $\Theta_1\coloneqq\Phi_{\sfA}(\Theta)$, where the subscript names the register on which a channel acts. If $Y_z$ denotes the columns of $Y$ with $\sfC=z$, then $\vecop(Y_z)=\sqrt{d/2}\,(V_{\sfA}\otimes V_{\sfR})\ket{\psi_z}$, so $Y_zY_z^\dagger=\frac d2(\Phi_{\sfA}\otimes\Psi_{\sfR})(\ketbra{\psi_z}{\psi_z})$, and, as $d/N=L^2$,
\[
 B=L^2\,\Psi_{\sfR}(\Theta_1),\qquad\Tr_{\sfR}\Theta_1=\Phi_{\sfA}(H).
\]
\emph{Comparing traces.} For Hermitian $A,C$ of possibly different sizes, if $\Tr f_\pm(A)\le\Tr f_\pm(C)$ for both signs, then, since $\Tr f_\pm(A)=\norm A_2^2\pm F(A)$,
\begin{equation}\label{eq:comparison}
 \abs{F(C)-F(A)}\le\norm C_2^2-\norm A_2^2 .
\end{equation}
Write $h$ for either $f_+$ or $f_-$; by \Cref{lemma:kernel}, $h$ is even, convex, differentiable, and nondecreasing on $[0,\infty)$, with $h(0)=0$. If $C$ acts on $\sfE\otimes\sfF$, where $\sfF$ has dimension $L$, and $A\coloneqq L^{-1}\Tr_{\sfF}(C)\otimes I_{\sfF}$, then $\Tr_{\sfF}(C-A)=0$ and $h'(A)=h'(L^{-1}\Tr_{\sfF}C)\otimes I_{\sfF}$, so \Cref{lemma:klein} gives
\begin{equation}\label{eq:average-trace}
 \Tr h\rbra*{L^{-1}\Tr_{\sfF}(C)\otimes I_{\sfF}}\le\Tr h(C).
\end{equation}
Let $H_1\coloneqq L\Phi_{\sfA}(\abs H)\otimes I_{\sfR_2}$ and $H_2\coloneqq L\Phi_{\sfA}(H)\otimes I_{\sfR_2}$. We compare along $H\otimes I_{L^2},H_1,H_2,B$; we go through $H_1$ because $\abs H$ is positive semidefinite, which the first step needs.
\begin{enumerate}[label=(\roman*),leftmargin=*]
 \item $L^2\Tr h(H)\le\Tr h(H_1)$. Purify $\abs H$ by $\ket\theta$ on $\sfA\sfE$, and let $T$ be $L$ times the marginal of $(V_{\sfA}\otimes I)\ket\theta$ on $\sfA_2\sfE$. Then $T$ has the nonzero spectrum of $L\Phi_{\sfA}(\abs H)$, and $L^{-1}\Tr_{\sfA_2}T$ has that of $\abs H$. By \Cref{eq:average-trace} with $\sfF=\sfA_2$, $\Tr h(\abs H\otimes I_L)\le\Tr h(L\Phi_{\sfA}(\abs H))$. Tensor with $I_{\sfR_2}$ and use that $h$ is even.
 \item $\Tr h(H_2)\le\Tr h(H_1)$. As $\Phi_{\sfA}$ is positive and $-\abs H\preceq H\preceq\abs H$, we have $-H_1\preceq H_2\preceq H_1$. In an eigenbasis of $H_2$, the diagonal of $H_1-\abs{H_2}$ is therefore nonnegative, and $h'(\abs{H_2})$ is diagonal with nonnegative entries. So \Cref{lemma:klein} gives $\Tr h(H_1)\ge\Tr h(\abs{H_2})=\Tr h(H_2)$.
 \item $\Tr h(H_2)\le\Tr h(B)$. Here $H_2=(L^{-1}\Tr_{\sfR_2}B)\otimes I_{\sfR_2}$; apply \Cref{eq:average-trace} with $\sfF=\sfR_2$.
\end{enumerate}

\emph{Squared norms.} The operator $\Theta$ and its two marginals have trace norm, hence Hilbert--Schmidt norm, at most $N/t$; so \Cref{eq:purities} with the input $\sfA$ and the reference $\sfR$ gives $L\norm{\Theta_1}_2^2=\norm\Theta_2^2+\gamma\norm{\Tr_{\sfA}\Theta}_2^2\le(1+\gamma)N^2/t^2$. Applying \Cref{eq:purities} also with a trivial reference to $\abs H$ and $H$, and with the input $\sfR$ and the reference $\sfA_1$ to $\Theta_1$,
\begin{subequations}\label{eq:squared-norms}
\begin{align}
 \norm{H_1}_2^2-L^2\norm H_2^2&=\gamma L^2\norm H_1^2\le\frac{2d}{t^2},\\
 \norm{H_1}_2^2-\norm{H_2}_2^2&=\gamma L^2\rbra*{\norm H_1^2-(\Tr H)^2}\le\frac{2d}{t^2},\\
 \norm{B}_2^2-\norm{H_2}_2^2&=\gamma L^3\norm{\Theta_1}_2^2\le\gamma(1+\gamma)L^2\frac{N^2}{t^2}\le\frac{4d}{t^2},
\end{align}
\end{subequations}
using $\gamma\le2/N$ and $L^2=d/N$. Applying \Cref{eq:comparison} to the three comparisons, starting with $A=H\otimes I_{L^2}$, and adding the bounds in \Cref{eq:squared-norms}, using $F(H\otimes I_{L^2})=L^2F(H)$, gives $\abs{F(B)-L^2F(H)}\le8d/t^2$. Divide by $d$.
\end{proof}

\subsection{A Schur complement and the cost of merging noise}\label{sec:schur}

The next lemma carries out Step~(4) for an arbitrary matrix $Y$.

\begin{lemma}[A Schur complement]\label{lemma:schur}
Let $d$ be a positive even integer and $0<\lambda\le t$. Let $Y$ be a complex $d\times d$ matrix, and let $\PauliZ\coloneqq\mathrm{diag}(I_{d/2},-I_{d/2})$ act on its columns. Let
\begin{equation}\label{eq:schur}
 M\coloneqq\begin{pmatrix}\lambda I_d&\sqrt\lambda\,Y\\ \ii\sqrt\lambda\,\PauliZ Y^\dagger&tI_d\end{pmatrix},\qquad
 B\coloneqq\frac{Y\PauliZ Y^\dagger}t .
\end{equation}
Then $\ln\det(MM^\dagger)=2d\ln(\lambda t)+F(B)$, and
\[
 0\le\S(MM^\dagger)-\S(MM^\dagger+I_{2d})-2d-\ln\det(MM^\dagger)\le\frac{5(2d+\norm Y_2^2)}{\lambda^2}.
\]
\end{lemma}

\begin{proof}
The identity for $\ln\det(MM^\dagger)$ follows from Schur's determinant formula. For the entropy, \Cref{lemma:klein} with $h(x)=x\ln x$ bounds the cost of merging $I_{2d}$ into $MM^\dagger$ by $\sum_sf(1/s)$, where $s$ runs over the singular values of $M$. It then remains to show that $M$ has few small singular values, which follows from the Hermitian part of $PM$ for a suitable unitary $P$.

\emph{The determinant.} The Schur complement of $M$ with respect to its lower right block is
\[
 M/(tI_d)=\lambda I_d-\sqrt\lambda\,Y\cdot\frac1t\cdot\ii\sqrt\lambda\,\PauliZ Y^\dagger=\lambda(I_d-\ii B),
\]
so $\det M=t^d\lambda^d\det(I-\ii B)$ by \Cref{lemma:det}. As $B$ is Hermitian,
\[
 \abs{\det(I-\ii B)}^2=\det(I+B^2),\qquad \ln\det(MM^\dagger)=\ln\abs{\det M}^2=2d\ln(\lambda t)+F(B).
\]
In particular, $M$ is invertible.

\emph{The cost of merging.} Apply \Cref{lemma:klein} to $MM^\dagger$ and $MM^\dagger+I_{2d}$ in both orders with $h(x)=x\ln x$. Since $h'(x)=1+\ln x$ and $\S(\omega)=-\Tr h(\omega)$, this gives
\[
 0\le\S(MM^\dagger)-\S(MM^\dagger+I_{2d})-2d-\ln\det(MM^\dagger)\le\ln\det\rbra*{I_{2d}+(MM^\dagger)^{-1}}=\sum_sf(1/s),
\]
where $s$ runs over the singular values of $M$ with multiplicity.

\emph{Small singular values.} The matrix $P\coloneqq\mathrm{diag}(I_d,\ii\PauliZ)$ is unitary, and
\[
 PM=\begin{pmatrix}\lambda I_d&\sqrt\lambda\,Y\\ -\sqrt\lambda\,Y^\dagger&\ii t\PauliZ\end{pmatrix},\qquad
 \frac{PM+(PM)^\dagger}2=\begin{pmatrix}\lambda I_d&0\\0&0\end{pmatrix}.
\]
Let $z=(u,v)$ be a unit right singular vector of $M$ with singular value $s$. Then $\lambda\norm u^2=\Real\bra zPM\ket z\le\norm{PMz}=s$. The second block row of $M$ gives $\abs{t\norm v^2+\ii\sqrt\lambda\braket{Y\PauliZ v}{u}}\le s$, so $t\norm v^2\le s+\sqrt\lambda\norm u\norm{Y\PauliZ v}\le s+\sqrt s\,\norm{Y\PauliZ v}$. As $\lambda\le t$ and $\norm u^2+\norm v^2=1$, we get $\lambda\le2s+\sqrt s\,\norm{Y\PauliZ v}$. Multiply by $\sqrt{f(1/s)}$ and use $f(1/s)\le\min\{s^{-2},s^{-1}\}$:
\[
 \lambda^2f(1/s)\le\rbra*{2+\norm{Y\PauliZ v}}^2\le5\rbra*{1+\norm{Y\PauliZ v}^2}.
\]
Summing over an orthonormal basis of right singular vectors gives $\lambda^2\sum_sf(1/s)\le5(2d+\norm{Y\PauliZ}_2^2)=5(2d+\norm Y_2^2)$.
\end{proof}

The determinant sees the Schur complement exactly, so $F(B)$ is read without any comparison of spectra. The phase $\ii$ plays two roles: it turns $\abs{\det(I-\ii B)}^2$ into $\det(I+B^2)$ for the indefinite $B$, and after the rotation $P$ it makes the Hermitian part of $PM$ equal to $\lambda I_d\oplus0$. The latter controls the sum $\sum_sf(1/s)$ even though individual singular values of $M$ can be small; for $\norm Y_2^2=d$, the error per column is at most $15/\lambda^2$.

\section{Proof of the main theorem}\label{sec:reduction}

The formal version of \Cref{thm:main-informal} is as follows.

\begin{theorem}[\QSD{} is in \QSZK{} in the full natural regime]
\label{thm:main}
Let $a,b\colon\Naturals\to[0,1]$ be efficiently computable functions with $b(n)<a(n)$ for every $n$. If $\Delta(n)\coloneqq a(n)-b(n)\ge1/\poly(n)$ for all sufficiently large $n$, then there is a deterministic polynomial-time Karp reduction from $\QSD[a,b]$ to $\QED[1/2]$, and thus $\QSD[a,b]\in\QSZK$. Moreover, before tensor amplification, the reduction produces circuits $Q'_0$ and $Q'_1$ whose output states satisfy $\S_2(\rho'_0)-\S_2(\rho'_1)\ge g$ on yes instances and $\S_2(\rho'_0)-\S_2(\rho'_1)\le-g$ on no instances, where $g=\Omega\rbra{\Delta^3/(k+\log(2/\Delta))^2}$ and $k$ is the number of output qubits of the input circuits.
\end{theorem}

This section completes the proof of \Cref{thm:main}: \Cref{lemma:average} sums the estimates of \Cref{sec:one-scale} over all cutoffs, which accounts for Steps~(1) and~(2); \Cref{lemma:circuits} implements Step~(5); and \Cref{sec:proof-main} gives the reduction.

Throughout this section, $k\ge1$ and $\varepsilon=2^{-r}\le1/16$ for an integer $r$, $J$ is the least power of two with $J\ge16(k+r+1)$, and $\lambda$ is the least power of four with $\lambda\ge64J/\varepsilon$. Thus $\sqrt\lambda$ is an integer and $64J/\varepsilon\le \lambda<256J/\varepsilon$. Consider circuits on $m$ qubits with $k$ output qubits, let $q\coloneqq\max\{k,m-k,J-1\}$ and $w\coloneqq2^q$, and pad $\sfA$ and $\sfR$ to $q$ qubits each. The \emph{cutoffs} are $u=t/N$ for the $J\lambda$ pairs $(j,t)$ with $0\le j<J$ and $\lambda\le t<2\lambda$, where $N\coloneqq2^{j+1}\le2w$. For each $j$, \Cref{lemma:one-scale} with $\ell=q-j$ gives $d_j=NL^2$ and a matrix $Y$. Pad $Y$ with $d_j/2$ zero rows to a $d_j\times d_j$ matrix; this changes neither $\norm Y_2$ nor $F(B)$. Let $M$ be as in \Cref{lemma:schur}, which depends on the pair, $j$, and $t$, and let
\[
 \calA(X)\coloneqq\sum_{j=0}^{J-1}\sum_{t=\lambda}^{2\lambda-1}\sbra*{\frac{\S(MM^\dagger)-\S(MM^\dagger+I)}{d_j}-2-2\ln(\lambda t)} .
\]

\subsection{Averaging over the cutoffs}

\begin{lemma}[Averaging]\label{lemma:average}
For every pair with $k$ output qubits, $\abs{\calA(X)-\pi\norm{\rho_-}_1}\le(24J+2)/\lambda<\varepsilon/2$.
\end{lemma}

\begin{proof}
The error has three sources: the error at each single cutoff, the error of the Riemann sum over $t$ at each level $j$, and the two tails of the integral in \Cref{lemma:kernel}\ref{item:integral} outside $[\lambda/2^J,\lambda)$. We bound them in turn.

\emph{Single cutoffs.} By \Cref{lemma:schur} with $\norm Y_2^2=d$ and \Cref{lemma:one-scale}, each summand of $\calA(X)$ differs from $F(N\rho_-/t)/N$ by at most $15/\lambda^2+8/t^2\le23/\lambda^2$, and the sum by at most $23J/\lambda$.

\emph{Riemann sums.} For fixed $j$, the function $v\mapsto F(N\rho_-/v)/N$ is nonincreasing, so its sum over $\lambda\le t<2\lambda$ exceeds its integral over $[\lambda,2\lambda]$ by at most its value at $v=\lambda$, which is at most $\norm{\rho_-}_1/\lambda\le1/\lambda$ since $f(y)\le\abs y$. With $u=v/N$, the integral is $\int_{\lambda/N}^{2\lambda/N}F(\rho_-/u)\,\dd u$, and these intervals tile $[\lambda/2^J,\lambda)$.

\emph{Tails.} It remains to bound the tails of $\int_0^\infty F(\rho_-/u)\,\dd u=\pi\norm{\rho_-}_1$. As $f(y)\le y^2$ and $\norm{\rho_-}_2\le1$, the integral over $[\lambda,\infty)$ is at most $1/\lambda$. As $f(y)\le2\sqrt{\abs y}$, the integral over $(0,\lambda/2^J)$ is at most $4\sum_i\sqrt{\abs{y_i}\lambda/2^J}\le4\sqrt{2^k\lambda/2^J}$ by the Cauchy--Schwarz inequality over the at most $2^k$ nonzero eigenvalues $y_i$ of $\rho_-$, and this is at most $1/\lambda$ if $J\ge k+4+3\log \lambda$. Indeed, $J\ge128$, $\log J\le J/16$, and $k+r+1\le J/16$ give $\log \lambda\le8+J/8$ and $k+4+3\log \lambda\le J/16+28+3J/8\le J$.

\emph{Total.} Adding up, the error is at most $(24J+2)/\lambda<32J/\lambda\le\varepsilon/2$.
\end{proof}

\subsection{The two circuits}

\begin{lemma}[The two circuits]\label{lemma:circuits}
Let $X^{(0)},X^{(1)}$ be the amplitude matrices of two pairs of circuits with common $m$ and $k$ as above. Given their descriptions, of total length $n'$, and $r$, one can construct, in deterministic time $\poly(n',1/\varepsilon)$, circuits $Q'_0,Q'_1$ whose output states satisfy
\[
 16\lambda^2\sbra*{\S(\rho'_0)-\S(\rho'_1)}=\calA\rbra*{X^{(0)}}-\calA\rbra*{X^{(1)}}.
\]
\end{lemma}

\begin{proof}
For each pair and each cutoff index, we first prepare a state that contains $\vecop(M)$ and the noise $\vecop(I_{2d})$, distinguished by a bit $\nu$. Keeping or discarding $\nu$ then yields output blocks proportional to $MM^\dagger\oplus I_{2d}$ or $MM^\dagger+I_{2d}$, whose entropies differ by $\S(MM^\dagger)-\S(MM^\dagger+I_{2d})$ up to a known normalization; these two circuits form a \QED{} instance for one log-determinant. The circuits $Q'_0,Q'_1$ form the tensor product of these instances for the pair $X^{(0)}$ and of the exchanged instances for the pair $X^{(1)}$, so the additivity of entropy gives the identity. Finally, we check that the construction is uniform.

\emph{Preparing $M$ and the noise.} Fix a pair and a cutoff index $(j,t)$, and write $d=d_j$. The rows and the columns of $M$ are indexed by a block bit and a register of $\log d$ qubits. We use $4\lambda$ unitaries $W_x$, $0\le x<4\lambda$, each of which prepares a unit vector from $\ket0$ on the row register, the column register, and a noise bit $\nu$, as follows:
\[
\begin{array}{c|c|c|c}
 \text{block}&\text{vector}&\nu&\text{number of unitaries}\\ \hline
 (1,1)&\vecop(I_d)/\sqrt d&0&\lambda\\
 (2,2)&\vecop(I_d)/\sqrt d&0&t\\
 (1,2)&\vecop(Y)/\sqrt d&0&\sqrt\lambda\\
 (2,1)&\ii\vecop(\PauliZ Y^\dagger)/\sqrt d&0&\sqrt\lambda\\
 (1,1)\text{ and }(2,2)&\vecop(I_d)/\sqrt d&1&1\text{ each}\\
 \text{none}&\text{a flag qubit set to }1&&\text{the rest}
\end{array}
\]
The vector $\vecop(Y)/\sqrt d$ is prepared as in \Cref{lemma:one-scale}, with a row qubit in the state $\ket0$ for the padding. For $\ii\vecop(\PauliZ Y^\dagger)/\sqrt d$, prepare $\vecop(\overline Y)/\sqrt d$ with the circuits $\overline{Q_z}$ and the real isometry, exchange the row and column registers, and apply $\PauliZ$ on $\sfC$ and the phase $\ii$, an $S=T^2$ gate on a qubit in the state $\ket1$. The counts total at most $\lambda+(2\lambda-1)+2\sqrt\lambda+2\le4\lambda$, as $\lambda\ge16$, and each $W_x$ computes its row of the table from $x$ by integer comparisons, which it then uncomputes. Apply $H^{\otimes\log(4\lambda)}$ to an index register in the state $\ket0$, then $\sum_x\ketbra xx\otimes W_x$, then $H^{\otimes\log(4\lambda)}$ again.\footnote{This is the equal-weight case of the linear combination of unitaries~\cite[Lemma~2.1]{Kot14}, \cite[Lemma~6 in version~2 on arXiv]{CKS17}.} Since $\bra0H^{\otimes\log(4\lambda)}\ket x=1/\sqrt{4\lambda}$ for every $x$, the component on which the index register is zero is $\frac1{4\lambda}\sum_xW_x\ket0$. By the table, its part on which the flag qubit is also zero is
\[
 \frac1{4\lambda\sqrt d}\rbra*{\vecop(M)\otimes\ket0_\nu+\vecop(I_{2d})\otimes\ket1_\nu}.
\]

Its squared norm is
\[
 p_t\coloneqq\frac{\norm M_2^2+2d}{16\lambda^2d}=\frac{\lambda^2+t^2+2\lambda+2}{16\lambda^2},
\]
using $\norm Y_2^2=d$.

\emph{The circuits.} For a pair $c\in\binset$, a cutoff index $(j,t)$, and a bit $b\in\binset$, the circuit $Q_{c,j,t,b}$ prepares the state above for the pair $c$ at the cutoff index $(j,t)$ and records in a fresh qubit, discarded at the end, whether the index register and the flag qubit are zero. If they are, it outputs the row register and a fresh bit, into which it copies $\nu$ if $b=1$ and which it leaves zero otherwise. If they are not, it routes the data to discarded registers and outputs a fixed state $\ket\bot$ orthogonal to everything else. In both cases it discards $\nu$ and the column register. This is a trace-preserving circuit without postselection. For $i\in\binset$, let $Q'_i$ be the tensor product of the circuits $Q_{c,j,t,[c=i]}$ over $c\in\binset$, $0\le j<J$, and $\lambda\le t<2\lambda$; thus $Q'_i$ keeps the bit $\nu$ for the pair $i$ and discards it for the other pair. Equivalently, $(Q'_0,Q'_1)$ is the tensor product of the instances $(Q_{0,j,t,1},Q_{0,j,t,0})$ and of the exchanged instances $(Q_{1,j,t,0},Q_{1,j,t,1})$.

\emph{The entropy difference.} Let $\alpha_j\coloneqq1/(16\lambda^2d_j)$. In the output of $Q_{c,j,t,b}$, the state $\ket\bot$ has weight $1-p_t$ for both values of $b$. As discarding $\nu$ removes the cross terms and tracing out the columns gives $MM^\dagger$ and $I_{2d}$, the rest of the output is $\alpha_j(MM^\dagger\oplus I_{2d})$ if $b=1$ and $\alpha_j(MM^\dagger+I_{2d})$ if $b=0$. Both have trace $\alpha_j(\norm M_2^2+2d)=p_t$, so the terms with $\ln\alpha_j$ cancel, and, as $\S(I)=0$, the output for $b=1$ has entropy larger than that for $b=0$ by $\alpha_j[\S(MM^\dagger)-\S(MM^\dagger+I)]$. Entropy is additive under tensor products, so $\S(\rho'_0)-\S(\rho'_1)$ is the sum of this quantity over $(j,t)$ for the pair $0$ minus the same sum for the pair $1$. Multiplying by $16\lambda^2$, the constants $2+2\ln(\lambda t)$ cancel between the two pairs, which gives the identity.

\emph{Uniformity.} Each of $Q'_0,Q'_1$ is a tensor product of $2J\lambda=O(J^2/\varepsilon)$ circuits $Q_{c,j,t,b}$. In each of them, the pair $c$ enters through the choice of input circuits, the level $j$ through the isometry, which has $O(q^2)$ gates, and $t$ only through comparisons of integers; the linear combination has $4\lambda$ indices, a power of two. Each row and column index of $M$ uses a block bit and $\log d_j=j+1+2(q+1)(q-j)=O(q^2)$ further qubits. All gates are exact over $\{H,T,\CNOT\}$. Thus the circuits can be written down in deterministic time $\poly(n',1/\varepsilon)$.
\end{proof}

\subsection{The reduction}\label{sec:proof-main}

\begin{proof}[Proof of \Cref{thm:main}]
By \Cref{lemma:qed}, it suffices to give a deterministic polynomial-time Karp reduction from $\QSD[a,b]$ to $\QED[1/2]$. The reduction has three steps. We first choose a dyadic precision $\varepsilon$ and a dyadic threshold $\tau$ between $b(n)$ and $a(n)$. We then construct a reference pair of states at trace distance exactly $\tau$. Finally, we apply \Cref{lemma:circuits} to the input pair and the reference pair, bound the resulting entropy difference by \Cref{lemma:average}, and amplify it by tensor powers.

\paragraph{The threshold.}
At the original input length $n$, try $r=1,2,\ldots$ with $\varepsilon\coloneqq2^{-r}$. Approximate $a(n),b(n)$ to within $\varepsilon/4$, round to multiples of $\varepsilon/2$, and clip to $[0,1]$; the resulting $\hat a,\hat b$ are within $\varepsilon/2$ of $a(n),b(n)$. Stop at the first $r$ with $\hat a-\hat b\ge16\varepsilon$, and let $\tau\coloneqq(\hat a+\hat b)/2$. The search terminates since $\Delta>0$, and success requires $\varepsilon\le1/16$, that is, $r\ge4$. Success at $r$ gives $\Delta\ge15\varepsilon$, and failure at $r-1$ gives $\Delta<34\varepsilon$; hence $r=O(\log(2/\Delta))$. Since $\abs{\tau-(a(n)+b(n))/2}\le\varepsilon/2$, the number $\td(\rho_0,\rho_1)-\tau$ is at least $7\varepsilon$ on yes instances and at most $-7\varepsilon$ on no instances.

\paragraph{The reference pair.}
If $k=0$, append an output qubit in the state $\ket0$ to both input circuits, and use the new value $k=1$ to choose $J$. This leaves the trace distance unchanged and changes the claimed bound only by a constant factor. Let $Q^{(1)}_0$ apply $H$ to $r+3$ qubits of $\sfR$, read them as an integer $x$, write the bit $[\,x\ge(1+\tau)2^{r+2}\,]$ into the first qubit of $\sfA$, and leave the other qubits of $\sfA$ in $\ket0$; let $Q^{(1)}_1$ be $Q^{(1)}_0$ followed by a bit flip of that qubit. As $\tau$ is a multiple of $2^{-r-2}$, the two output states are $\mathrm{diag}(\frac{1\pm\tau}2,\frac{1\mp\tau}2)\otimes\ketbra00^{\otimes(k-1)}$, at trace distance $\tau$. Pad $\sfR$ so that all four circuits have the same number of qubits.

\paragraph{The instance.}
Apply \Cref{lemma:circuits} to the input pair $X^{(0)}$ and the reference pair $X^{(1)}$. By \Cref{lemma:average}, $16\lambda^2[\S(\rho'_0)-\S(\rho'_1)]$ differs from $\pi(\td(\rho_0,\rho_1)-\tau)$ by less than $\varepsilon$, so it is greater than $(7\pi-1)\varepsilon>20\varepsilon$ on yes instances and less than $-20\varepsilon$ on no instances. Since $\ln2<1$, the difference $\S_2(\rho'_0)-\S_2(\rho'_1)$ has the required sign and magnitude greater than
\[
 g\coloneqq\frac{\varepsilon}{\lambda^2}>\frac{\varepsilon^3}{2^{16}J^2}=\Omega\rbra*{\frac{\Delta^3}{(k+\log(2/\Delta))^2}},
\]
using $\lambda<256J/\varepsilon$, $\varepsilon>\Delta/34$, and $J=O(k+\log(1/\varepsilon))$. Entropy is additive under tensor products, so $\lambda^2/\varepsilon$ copies of $\rho'_0$ and of $\rho'_1$ give an instance of $\QED[1/2]$. Since $1/\varepsilon<34/\Delta=\poly(n)$, the construction runs in deterministic time $\poly(n)$; the search for $r$ halts at every input length, and finitely many input lengths contribute only a constant.
\end{proof}

\bibliographystyle{alphaurlQ}
\bibliography{qPolarization}

\end{document}